\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{15334A}
\definecolor{link}{HTML}{006862}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Two non-self-dual CM L-functions with numerically double central zeros and two independent points},pdfauthor={Jannik Wappler}}
\newcommand{\OO}{\mathcal O}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\e}{\mathrm e}
\newcommand{\ord}{\operatorname{ord}}
\newtheorem{theorem}{Theorem}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Two non-self-dual CM $L$-functions with\\[3pt]
numerically double central zeros\\[3pt] and two independent points\par}
\medskip
{\large Jannik Wappler\par}
\medskip
\begin{minipage}{.93\linewidth}\small\itshape
OpenAI Codex carried out the search, computations, proof development and
writing under the author's direction. A different AI system independently
audited the two examples. The work has yet to receive human expert review.
\end{minipage}
\end{center}
\begin{abstract}
We exhibit two order-six division characters of the elliptic curve
$y^2=x^3+1$ over $\Q(\sqrt{-3})$. The corresponding Hecke $L$-functions
of levels $20\,772$ and $9\,732$ vanish at the center. For each we prove
that the order is at most two and exhibit two points independent over
the CM ring in the corresponding component. Two interval computations
give $|L'(1)|<10^{-86}$. We do not prove $L'(1)=0$.
The examples arose among 135 exact central zeros in a search of
1,528 dual pairs.
\end{abstract}

\section{The two characters}
Let $t=(1+\sqrt{-3})/2$ with positive imaginary part, $K=\Q(t)$,
$\OO=\Z[t]$, and $E:y^2=x^3+1$. Use the CM action on differentials
given by this embedding. Write $\psi$ for the Hecke character giving
arithmetic Frobenius on division points. For a split prime $\ell$ let
$m=\ell-1$, let $g$ be the least positive primitive root modulo $\ell$,
and put $r=g^{m/6}$. Order the residue factors by $t\mapsto r,r^{-1}$.
Define
\[
 \chi(g^u,g^v)=\exp(2\pi i(Au+Bv)/m),\qquad
 \rho=\bar\psi\,(\chi\circ\psi).
\]
We use the primitive, uncompleted $L(\rho,s)$ with center $s=1$.
The two rows fix the choice between conjugate series.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$\ell$ & $g$ & $r$ & $(A,B)$ & Dual label & Level $N$\\
\midrule
577 & 5 & 364 & $(0,480)$ & $(96,0)$ & 20772\\
811 & 3 & 681 & $(0,675)$ & $(135,0)$ & 9732\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}\label{main}
For each row $\rho$ is non-self-dual and
$1\le\ord_{s=1}L(\rho,s)\le2$.
In $E(K(E[\ell]))$ the submodule on which $\sigma$ acts by
$[\chi(\sigma)]$ contains two $\OO$-independent points. Here $\chi$
is evaluated on the division representation. The associated sextic
twist in Section~\ref{points} has trivial $K$-rational torsion.
\end{theorem}

\paragraph{Numerical conclusion.}
Both first-derivative enclosures contain zero and lie in the disk of
radius $10^{-86}$. We call the zeros \emph{numerically double}.
We have no proof that either first derivative vanishes.

\newpage
\section{An exact central zero from a division sum}\label{zero}
Set $\delta=2t-1$. The ring $\OO$ is Euclidean. By CM reciprocity
\cite[Ch.~II]{sil}, $\psi((\alpha))=\epsilon(\alpha)\alpha$ on good ideals,
where the unit makes the generator $1\bmod 2\delta$. Indeed $E[2]$
and $E[\delta]=\langle(0,1)\rangle$ are rational over $K$, and the six
units map bijectively to $(\OO/2\delta)^\times$. The Chinese remainder
theorem then gives the full division image by prescribing arbitrary unit
residues at $\ell$ while keeping the primary congruence.

On generators $\rho((\alpha))=\bar\alpha\,\xi(\alpha)$, where
$\xi=\chi\epsilon^e$ and $e=A-B-1\bmod6$. The character $\xi$ takes
values in $\mu_6$ and satisfies $\xi(z)=z$ on units. Its conductor $(f)$
is the second prime over $\ell$ times $2^{[3\nmid e]}\delta^{[2\nmid e]}$,
since the two auxiliary unit quotients have orders three and two.
Here $e=5,2$ respectively. Put $M=f\bar f$, $N=3M$. The additive
order of $1/f$ modulo $\OO$ is $n=M/\gcd(f_0,f_1)$ for $f=f_0+t f_1$.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$\ell$ & $f$ & $M$ & $n$ & Upper bound for $6n^2\sqrt M\,|L(\rho,1)|$\\
\midrule
577 & $70-92t$ & 6924 & 3462 & $3.0\cdot10^{-19}$\\
811 & $-50-12t$ & 3244 & 1622 & $3.0\cdot10^{-20}$\\
\bottomrule
\end{tabular}
\end{center}
These deliberately loose bounds come from Section~\ref{analytic}.
We explain why any bound below one suffices.

Use the auxiliary curve $y^2=x^3-1$ with differential $dx/(2y)$,
lattice $\Lambda=\Omega\OO$ and coordinates $(\wp,\wp'/2)$.
The real period $\int_1^\infty dx/\sqrt{x^3-1}$ exceeds two.
Since $\bar\Omega/\Omega$ is a unit, a unit multiple of $\Omega$ or
$\delta\Omega$ is real, so $|\Omega|>1$. Write
$Z(z)=\zeta_\Lambda(z)-\pi\bar z/\operatorname{area}(\Lambda)$. Then
\[
 \sum_{a\bmod f}^{*}\xi(a)Z(\Omega a/f)=6fL(\rho,1)/\Omega.
\]
Indeed group generators by residue in the series for $\rho$.
The lattice kernel $\sum_{\omega\in\Lambda}\overline{z+\omega}/|z+\omega|^{2s}$
continues to $Z(z)$ at 1. For $\omega\ne0$ subtract
$|\omega|^{-2s}(\bar\omega+(1-s)\bar z-sz\bar\omega/\omega)$.
The remainder converges locally near 1 to the zeta expansion including
the origin term. Unit symmetry kills the outer terms and disk counting
gives residue $\pi/\operatorname{area}(\Lambda)$ for the lattice norm sum.

Let $P_a$ correspond to $\Omega a/f$. For $1\le k\le n-2$ the addition
law gives $Z((k+1)P_a)-Z(kP_a)-Z(P_a)=s_k$, the chord slope through
$P_a,kP_a$ with tangent at $k=1$. Thus $nZ(P_a)=-\sum_k s_k$.
At every finite place, nonzero $n$-torsion $R$ satisfies
$v(x(R))\ge-2v(n)$, since for nonintegral $x$ the parameter $u=-x/y$
has valuation $-v(x)/2$ and $[n]u=nu+O(u^2)$ with integral coefficients
cannot vanish if $v(u)>v(n)$. The chord formula for $s_k^2$ as the sum
of the three abscissae makes $ns_k$ integral.

Consequently $6n^2 fL(\rho,1)/\Omega$ is an algebraic integer.
Every automorphism fixing $K$ fixes $\xi$ and permutes the $P_a$ by
multiplication by a unit modulo $f$, changing the sum by a root of unity.
Complex conjugation covers all other embeddings. The table therefore
forces the absolute integer norm below one, proving exact vanishing.

\newpage
\section{An upper bound on the order}\label{analytic}
Write $a_j=\sum_{\mathrm N\mathfrak a=j}\rho(\mathfrak a)$,
$h=2\pi/\sqrt N$ and $\Theta(v)=\sum_{j\ge1}a_j\e^{-hjv}$.
With the positive additive character the functional equation reads
\[
 \Theta(v)=Wv^{-2}\overline{\Theta(1/v)},\qquad
 W=-f^{-1}\sum_{a\bmod f}\xi(a)\exp(2\pi i\Tr_{K/\Q}(a/(f\delta))).
\]
For the sign, sum over all generators and divide by six. Under
$\operatorname{Re}(z\bar y)$ the dual of $f\OO$ has $\bar y=2b/(f\delta)$.
The negative-exponent transform of $\bar z\e^{-\pi c|z|^2}$ is
$-i\bar y c^{-2}\e^{-\pi |y|^2/c}$. Poisson summation on the residue
classes gives the Gauss sum times $\bar\xi(b)$ by primitivity. Substitution
of $c=2v/\sqrt N$ and covolume $\sqrt3 M/2$ gives the formula.

Let $F_T(z)=\Gamma(1+z)(hT)^{-z}L(\rho,1+z)$ and define
\[
 I_k(x)=\int_x^\infty \e^{-u}\log^k(u/x)\,du,\qquad
 S_k(v)=\sum_{j\ge1}(a_j/j) I_k(hjv).
\]
Splitting the Mellin integral at $T$ and reflecting the lower part yields
$F_T^{(k)}(0)=S_k(T)+(-1)^kW\overline{S_k(1/T)}$. With
$c=\gamma+\log(hT)$, at the center
\[
 L=F_T(0),\quad L'=F_T'(0)+cL,\quad
 L''=F_T''(0)+2cL'-(c^2+\pi^2/6)L .
\]

\paragraph{Integration.}
The first implementation uses 448-bit Arb arithmetic \cite{arb},
$T=1$, the Gauss sum and one generator $x+ty$ per ideal with $x>0,y\ge0$.
Here $I_0(x)=\e^{-x}$ and $I_1(x)=E_1(x)$ by parts.
For $S_2(1)$ we integrate $h\Theta(v)\log^2 v$ on dyadic intervals
$[V,2V]$. Retain $j\le250/(hV)$. From $|a_j|\le\sqrt j\,\tau(j)\le2j$
and $\log^2v\le v^2$, the error starting at the first omitted $j=b$,
even integrated to infinity, is at most
\[
 \frac{2\e^{-hbV}}{1-\e^{-hV}}
 \left(V^2+\frac{2V}{hb}+\frac2{(hb)^2}\right).
\]
Stop when $b=1$. The numerical integrator returns complex balls.

\paragraph{Series.}
The second implementation uses 1152 bits, prime ideal Euler recurrences,
$T=9/8$ and $W=T^2\Theta(T)/\overline{\Theta(1/T)}$ with denominator
bounded away from zero. Expanding $x^{-z}\Gamma(1+z,x)$ at zero by
subtracting the lower incomplete gamma series gives, for $u=\gamma+\log x$,
\[
 I_1(x)=-u-\sum_{j\ge1}\frac{(-x)^j}{j!\,j},\qquad
 I_2(x)=u^2+\frac{\pi^2}{6}+2\sum_{j\ge1}\frac{(-x)^j}{j!\,j^2}.
\]
All arguments are below 320. After 1,550 terms the successive absolute
ratios are below $1/2$, so twice the first omitted magnitude suffices.
Both methods bound the remaining series using $I_k(x)\le k!\e^{-x}$
for $x\ge1$, since $\log(u/x)\le u-x$ there.

\newpage
\section{Numerical results and search population}
For the series method let $H=\lceil250T/h\rceil$ and $q=\e^{-h/T}$.
The error beyond $H$ in either $S_k$ is at most $k!B$ with
$B=2q^{H+1}/(1-q)$. The corresponding theta error is
$B(H+1+q/(1-q))$. The same bounds with $T=1$ apply to the first
method for $k=0,1$. All rounding and truncation errors are included
before division and differentiation.

\begin{center}
\begin{tabular}{rll}
\toprule
$\ell$ & $W$ & $L''(\rho,1)$\\
\midrule
577 & $0.901924-0.431895i$ & $13.096033936207-2.973890884512i$\\
811 & $0.894969+0.446129i$ & $\phantom{1}8.760526097771+2.062475760142i$\\
\bottomrule
\end{tabular}
\end{center}
The errors per coordinate are below $10^{-6}$ and $10^{-12}$, respectively.
The nonreal root numbers distinguish each series from its dual, whose
coefficients are conjugate by reindexing ideals under field conjugation.
The second derivatives exclude zero. Together with Section~\ref{zero}
this proves the analytic bounds of Theorem~\ref{main}.

\paragraph{Evidence about the first derivative.}
For each row each method gives a complex interval containing zero with
$|L'(\rho,1)|<10^{-86}$. The check uses the full derivative formula
before substituting the exact central zero. The result is consistent with
a double zero and also with a simple zero of very small derivative.
The distinction is essential because the functional equation at a zero
only requires $L'=-W\overline{L'}$, which allows nonzero values.

\subsection*{How the examples were selected}
The search covered split primes $\ell\ge5$ on the Eisenstein curve and
on $y^2=x^3-x$ over $\Q(i)$. For the latter use $t=i$ and $w=4$,
and otherwise $w=6$. In the label convention replace $m/6$ in the
residue map by $m/w$. Require $A+B\ne0\bmod m$. Take the union of
two prespecified sets, identifying each label with $(-B,-A)\bmod m$.
\begin{enumerate}
\item For orders dividing $w$, use level at most $400\,000$ and
$\ell\le997$ for one active factor or $\ell\le251$ for two. Include
quadratic twists by signed squarefree $d\equiv1\bmod4$ with
$1<|d|\le59$ and $(d,6\ell)=1$ when $A-B-1$ is odd.
\item On the base curves also use $97<\ell\le151$, orders through
16 and level at most $150\,000$.
\end{enumerate}
Omit previously screened base rows with $\ell\le97$. The result is
1,528 dual pairs. Of these 135 have exact central zeros, and 133 have
certified simple zeros. The two rows below $0.1$ triggered the
high-precision calculation. The next smallest magnitude exceeds $1.29$.
\begin{center}\small
\begin{tabular}{lrrrrrrr}
\toprule
$|L'|$ & $[0,.01)$ & $[.01,.1)$ & $[.1,.5)$ & $[.5,1)$ & $[1,2)$ & $[2,4)$ & $[4,\infty)$\\
\midrule
Zero pairs & 2&0&0&0&3&42&88\\
\bottomrule
\end{tabular}
\end{center}
These counts describe the selected range. Related characters need not
give independent observations.

\newpage
\section{Two points in each component}\label{points}
For the labels of Theorem~\ref{main} take $E_b:y^2=x^3+b$.
Each pair of integers $(a,c)$ below denotes $a+ct$.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$\ell$ & $b$ & $x(P)$ & $y(P)$ & $x(Q)$ & $y(Q)$\\
\midrule
577 & $(-8,27)$ & $(2,-1)$ & $(-2,-3)$ & $(0,-2)$ & $(-3,-3)$\\
811 & $(-111,168)$ & $(-4,2)$ & $(-3,-12)$ & $(6,-4)$ & $(5,-12)$\\
\bottomrule
\end{tabular}
\end{center}
Substitution using $t^2=t-1$ verifies the equations. To see the component,
write $u^6=b$, $\kappa_b(\sigma)=\sigma(u)/u$. The map
$\phi:E\to E_b$ scales coordinates by $u^2,u^3$. Since CM units $z$
act by $z^{-2},z^{-3}$, we have $\sigma\phi=\phi[\kappa_b(\sigma)^{-1}]$.
Thus $\sigma(\phi^{-1}P)=[\kappa_b(\sigma)]\phi^{-1}P$, and similarly
for $Q$.

\paragraph{Identifying the sixth root.}
It is convenient to check $\bar b$ against the dual label $(m/6,0)$.
The Kummer class for that character lies among the $6^5$ products
of $t,2,\delta,\pi,\bar\pi$ with exponents from 0 to 5. Indeed it is
unramified outside $2,3,\ell$, so other valuations are multiples of
six, and $\OO$ is principal. Here $\pi$ generates the first prime and
is primary. At each split place of norm $q\le31$ away from $2,3,\ell$,
compare the residue $c^{(q-1)/6}$ of each candidate $c$ with the reduction of the dual
character on the primary generator. The unique survivors are
\[
\begin{array}{c|c|c|c}
\ell&\pi&\text{exponents}&\bar b\\ \hline
577&(-27,8)&(2,0,0,1,0)&(19,-27)\\
811&(31,-6)&(0,0,3,1,0)&(57,-168).
\end{array}
\]
Conjugating the argument and value takes $(A,B)$ to $(-B,-A)$.
Thus $b$ gives the label $(0,5m/6)$ and $K(u)\subseteq K(E[\ell])$.

\paragraph{Independence.}
At the places $(q,t\bmod q)=(7,5),(13,10)$ the orders of the
reduced groups are $12,19$ for $\ell=577$ and $12,21$ for $\ell=811$.
For the latter include $(31,6)$ of order 28. Each list has gcd one.
Good reduction is injective on torsion at these split places by the
formal logarithm on $q\Z_q$, so $E_b(K)_{\rm tors}=0$.

For a root $a$ of $X^3+b$ in a reduction, take the square class of
$x-a$, with value $3a^2$ at $(a,0)$ and 1 at infinity. This is a
homomorphism by evaluating the cubic minus the squared chord at $a$
(and dividing by $X-a$ first for a chord through $(a,0)$).
The rows below give its bits on $P,tP,Q,tQ$, with 1 for a nonsquare.
\begin{center}\small
\begin{tabular}{lcc}
\toprule
$\ell$ & $(q,t\bmod q,a)$ in row order & Rows over $\mathbf F_2$\\
\midrule
577 & $(7,5,3),(7,5,5),(19,8,1),(19,8,7)$ & $0101,1111,1011,0110$\\
811 & $(7,5,3),(7,3,3),(7,3,5),(31,6,7)$ & $1000,1110,0111,0010$\\
\bottomrule
\end{tabular}
\end{center}
Both matrices have rank four. Divide any integral relation by the common
power of two to contradict this rank. This proves $\OO$-independence
and completes the proof of Theorem~\ref{main}.

\newpage
\section{Comparison and the remaining question}
\paragraph{The example at level 1154.}
Best et al.\ \cite[Section~9.4]{best} report analytic rank two for the
non-self-dual orbit \texttt{1154.2.e.a}. They identify the abelian
surface attached to this pair of conjugate forms with the isogeny class
of the Jacobian of
\[
 y^2=x^6-12x^5+34x^4-18x^3-11x^2+6x+1 .
\]
They report rational Mordell--Weil rank four, hence rank two over
$\Z[\zeta_3]$, and an interval upper bound of two on the analytic
order. For the lower bound they cite Kato's Corollary~14.3
\cite[p.~235]{kato}. That corollary assumes central nonvanishing.
If $L(f,1)\ne0$, its conjugate also has nonzero value, so the Jacobian
has nonzero central value and the corollary would force rank zero.
This excludes order zero. A simple zero does not meet the
nonvanishing hypothesis. As far as we can see, the cited argument
therefore gives
\[
 1\le\ord_{s=1}L(f,s)\le2 .
\]
This observation concerns the scope of the citation. It is consistent
with the reported numerical order two.

\paragraph{Database coverage.}
In the LMFDB search recorded for this work \cite{lmfdb}, the only
classical newform orbit listed as non-self-dual with analytic rank at
least two was \texttt{1154.2.e.a}. Neither of our forms was listed.
The weight-two records returned at levels $9732$ and $20772$ all had
trivial character. Our nebentypus on rational units is the quadratic
character of $K$ times $\xi$ restricted to those units, and its
$\ell$-part has order six. The database warned that many analytic
ranks were uncomputed. The search describes its coverage at the time
of comparison. We make no priority claim.

\paragraph{Why the derivative remains open.}
A theorem bounding the component rank by one at a simple zero would
exclude that possibility here. The expected relation is the
Bloch--Kato order conjecture \cite[Section~0]{nek}. In the weight-one
cohomology convention, shift the component by one so that its
$L$-function at $s$ is $L(\rho,s+1)$. For its realization $V$, the
predicted order at zero is
\[
 \dim H^1_f(K,V^*(1))-\dim H^0(K,V^*(1)),
\]
over the coefficient field. The invariant term vanishes by finite
torsion over the splitting field. The Kummer images of the two points
give the expected lower bound two on the Selmer side, using the
matching CM line under the Weil pairing. The equality of this dimension
with the analytic order is precisely the missing input for this route.

Section~9 of the earlier note \cite{note} discusses a related
Bloch--Kato reduction for non-self-dual cubic components. Its family
explicitly excludes $\Q(\sqrt{-3})$ and uses a cyclic cubic extension.
Here the characters have order six over that excluded field. We use
the comparison only to explain the obstruction. The point calculation
alone supplies no upper bound on the Mordell--Weil rank.

\newpage
\appendix
\section{Verification guide}
The ancillary files require Python 3.10 or later and
\texttt{python-flint} 0.9.0. Enable assertions. From the directory
containing the scripts run either command.
\begin{verbatim}
python -B verify.py quick
python -B verify.py full 6
\end{verbatim}
Quick mode checks the two labels, the conjugation of the twists, the
point equations, torsion and independence, and the analytic bounds by
the integration method. The second point check multiplies reductions
by the odd part of the group order at selected places and tests every
nonempty subset of the four images. Full mode also runs the independent
series calculation, checks that the two sets of intervals overlap and
regenerates the entire screen in temporary storage. The optional integer
is the worker count. No network access is required.

\paragraph{Files and conventions.}
The table \texttt{candidates.csv} gives the two characters, parameters,
points and rounded second derivatives in the orientation of the theorem.
The file \texttt{pairs.csv} has one row per dual pair. It records
the conductor generator, level, additive order, root number, central
value, and for zeros the certificate and derivative magnitude. The
column \texttt{bin} is numbered from zero in increasing order.

\paragraph{Certification of the wider search.}
For Gaussian inputs use the auxiliary curve $y^2=x^3-x$, with primary
multiplier modulo $(1+i)^3$. The auxiliary conductor for $e=0,2$ or
odd is generated by $1,2$ or $(1+i)^3$, respectively. The square of
the primary multiplier on odd $x+iy$ is $(-1)^y$. For either field an
odd $e$ retains the extra quadratic twist on norms, adding the conductor
factor $|d|$ by primitivity at each prime of $d$. For both auxiliary
curves the primitive real period exceeds two and a real period is at
most $\sqrt3|\Omega|$. In the general division sum replace 6 by $w$.
Automorphisms fixing the CM field now power the finite character by
$j\in(\Z/m)^\times$ with $j\equiv1\bmod w$. The verifier bounds every
corresponding conjugate up to duality. The screen uses 168 and 176 bits,
with cutoffs $\lceil70/h\rceil$ and $\lceil110T/h\rceil$, respectively.

\paragraph{Acknowledgements.}
OpenAI Codex assisted with the mathematical analysis, implementation and
exposition. A separate AI system checked the division sums, derivatives,
point certificates, literature and database comparison independently.

\end{document}